\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[letterpaper,margin=1.1in,top=0.95in,bottom=1in]{geometry}
\usepackage[hidelinks,pdftitle={Counterexamples to two estimates in a computer-assisted proof of time-periodic flow past a cylinder}]{hyperref}
\newtheorem{thm}{Theorem}

\newcommand{\D}{\mathcal D}
\newcommand{\U}{U^\sharp}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\dtau}{\partial_\tau}
\newcommand{\gradp}{\nabla^\perp}
\newcommand{\av}[1]{\langle #1\rangle_\tau}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\pa}[1]{\langle #1\rangle}
\newcommand{\code}[1]{\texttt{\small #1}}

\title{Counterexamples to two estimates in a computer-assisted proof of time-periodic flow past a cylinder}
\author{Xurui Liu\\\small Contributor}
\date{3 January 2027\\[.4em]
\small\itshape Preliminary manuscript for review. Human verification is pending.}

\begin{document}
\maketitle
\begin{abstract}
A change of slope in the width of an axis correction produces a jump in the tangential velocity used in an adjoint multiplier. We construct smooth solenoidal tests with bounded graph norm for which the viscous pairing tends to minus infinity. The obstruction survives any finite family of bounded defect functionals. Independently, a single combination of the 35 published response fields violates two phase-derivative bounds. Both conclusions concern the specified construction at diameter Reynolds number 50. They do not decide whether such a periodic flow exists.
\end{abstract}

\section{The two claims}
The proposed proof in \cite{P} corrects an approximate flow in the exterior
\(E=\{(x,y):x^2+y^2>1\}\) of a fixed cylinder. Its right inverse requires an estimate over \emph{all} smooth tests. Its nonlinear argument also needs uniform bounds on a finite family of explicit responses. We examine these steps separately using the data at the commit in \cite{R}.

Write \(\nu=1/25\), \(\tau=\Omega t\), and use the measure \(dx\,dy\,d\tau/(2\pi)\) with phase of period \(2\pi\). The tests in \(\D\) of \cite[\S2]{P} are smooth real fields \(z=\gradp\psi=(\psi_y,-\psi_x)\). Both \(\psi\) and its gradient vanish at the wall, the gradient vanishes for large radius, and
\(z(x,-y,\tau+\pi)=(z_1,-z_2)(x,y,\tau)\).
We only need compactly supported stream functions. For the published approximate velocity \(U\), set
\[
 L^*z=-\bar\Omega\dtau z-U\cdot\nabla z+(\nabla U)^Tz-\nu\Delta z .
\]
Write \(J_0\) for the multiplier before the division by \(0.997\) in \cite[\S4]{P}. The estimate required in \cite[Theorem~3.1]{P} is
\[
  \pa{L^*z,J_0z}/.997+\sum_{i=1}^{35}\beta_i e_i(z)^2\ \ge\ \norm{z}_+^2
       \qquad (z\in\D). \tag{A}
\]

\begin{thm}\label{t:jump}
For the piecewise width specified on p.~48 of \cite{P}, there are \(z_\ell\in\D\) with only harmonics \(0,\pm2\), with \(J_0z_\ell\in L^2\), such that
\[
 \sup_\ell\big(\norm{z_\ell}_++\norm{J_0z_\ell}_2\big)<\infty,\qquad
 \pa{L^*z_\ell,J_0z_\ell}\longrightarrow-\infty .
\]
In particular, the inequality in Proposition~4.2 fails for this multiplier.
\end{thm}
\begin{thm}\label{t:phase}
For the fields and rescaled weights of \cite[\S\S4,11,14]{P}, there is one real vector \(c\) with \(|c|<1\) for which
\[
 \norm{\dtau Xc}_2>819,\qquad |d_X(c)|\,\norm{\dtau Xc}_2>5470 .
\]
The corresponding upper bounds in Proposition~4.4 are \(520\) and \(3480\). The first harmonic alone satisfies \(\norm{(Xc)^{(1)}}_2>819\), where the superscript includes both frequencies \(\pm1\).
\end{thm}

\section{A jump inside the strip}
On the supports and harmonics used below, the phase multiplier \(\mathcal H\) vanishes, the second radial weight is zero, and \(T\psi=\psi\). Thus \cite[eqs.~(2.3)--(2.4)]{P} reduce to
\begin{align}
 \phi_\psi&=(\bar\Omega\dtau+\U\cdot\nabla)\psi,\qquad
 J_0z=z-T\gradp(\eps\phi_\psi),\label{eq:j}\\
 \norm z_+^2&=.3\nu\norm{\nabla z}_2^2+.002\norm{\widetilde z}_2^2
              +.2\|\sqrt\eps\,\nabla\phi_\psi\|_2^2 .\label{eq:n}
\end{align}
Here \(\widetilde z\) has its temporal mean removed, \(\eps(r)\) is smooth and positive locally, and \(T\) is the real self-adjoint phase filter with weights \(1,1,1,1,.7,.35,0,\ldots\) indexed by \(|k|\). It still acts on the product in \eqref{eq:j}. Only the multiplier and graph use \(\U\). The operator \(L^*\) uses \(U\).

\paragraph{Width and traces.}
Let \(h_*=1/200,\ x_*=1+h_*,\ y_*=h_*/2\) and \(p(\tau)=\sqrt2\cos(2\tau)\). Use \([v]=v(x_*+,y,\tau)-v(x_*-,y,\tau)\). We take the instruction in \cite[p.~48]{P} literally. For the second harmonic near \(x_*\), the downstream correction to the stream function is the corresponding component of
\[
 C^c=\tfrac12w(x,\tau)y^2(1-y/h(x))^3,\qquad
 h(x)=\min(x-1,h_*),\qquad 0<y<h(x),
\]
where \(w\) is the vorticity trace from above on the axis. Put \(w_p=\av{wp}\), with brackets denoting phase average. Since \([h']=-1\) and the velocity correction is \((C^c_y,-C^c_x)\),
\begin{equation}\label{eq:d}
 [U^\sharp_1]=0,\qquad
 d(y):=\av{[U^\sharp_2]p}
 =\frac{3w_p(x_*)}{2h_*^2}\,y^3(1-y/h_*)^2 .
\end{equation}
Only the derivative in \(x\) differentiates the width. The first equality holds for the whole field. Other harmonics do not affect the second equality. On each side, incompressibility gives
\(\av{[\partial_x U^\sharp_1]p}=-d'(y)\).
The local data calculation in Section~5 gives
\[
 4.063\,10^{-15}< w_p(x_*) <4.065\,10^{-15}.
\]
In particular \(d(y_*)=3h_*w_p(x_*)/64>9.52\cdot10^{-19}\). Only the strict sign is needed.

\paragraph{Why the test domain matters.}
Choose an open rectangle about \((x_*,y_*)\), with half-widths at most \(1/2000\), inside the strip on both sides. It misses the wall, the axis, the steady correction and all joining circles. The uncorrected field has bounded derivatives there, and the corrected coefficients are piecewise smooth up to the cut. A smooth compactly supported steady stream function locally equal to \(y\), extended by odd reflection, makes \(\phi_\psi\) jump, so its weak gradient has a line measure. Even if one restricts attention to tests for which \eqref{eq:n} is finite, the estimate still fails.

\paragraph{A fixed field.}
Take \(X=x-x_*\), a smooth compactly supported cutoff \(\chi(x)\) equal to one near \(x_*\), and a smooth bump times \(y-y_*\), denoted by \(\eta(y)\), equal to \(y-y_*\) near \(y_*\). Set \(\psi_a=X\chi(x)\eta(y)\) and \(a=\gradp\psi_a\). Use supports in the rectangle, extend the stream functions oddly across \(y=0\), and set them to zero elsewhere. This gives precisely the required symmetry for the two even time harmonics.

\section{The viscous pairing}
Since \(\partial_y\psi_a=0\) on the cut, \(\phi_{\psi_a}\) is continuous. The second component of \(J_0a\), however, contains \(+T\partial_x(\eps\phi_{\psi_a})\). Using \(Tp=p\), \eqref{eq:d} and the common trace of \(\phi_{\psi_a}\) gives
\begin{equation}\label{eq:j2}
 j(y):=\av{[(J_0a)_2]p}
   =\eps\big(\sqrt{x_*^2+y^2}\big)\big(d(y)\eta'(y)-d'(y)\eta(y)\big).
\end{equation}
In particular \(j(y_*)>0\). Choose a smooth nonzero \(g\ge0\) compactly supported where \(j>0\) in the upper rectangle. Take \(f\in C_c^\infty(-1,1)\) equal to \(s^2/2\) near zero. With \(s=X/\ell\), set
\[
 \psi_\ell=\ell^{3/2}f(s)g(y)p(\tau),\qquad b_\ell=\gradp\psi_\ell,\qquad
 z_\ell=a+b_\ell .
\]
Use the same odd extension. The stream function and both first derivatives of \(\psi_\ell\) vanish on the cut. Hence \(\phi_{\psi_\ell}\) is continuous too. Its weak gradient is the ordinary piecewise gradient. On a set of width \(2\ell\) the first and second spatial derivatives of \(\psi_\ell\) are \(O(\ell^{1/2})\) and \(O(\ell^{-1/2})\). Phase differentiation preserves these orders. This proves the boundedness assertions of Theorem~\ref{t:jump} by \eqref{eq:j}--\eqref{eq:n}. Every functional \(e_i\) in \cite[\S2]{P} pairs the vorticity of the test with a fixed locally square-integrable density, so each \(e_i(z_\ell)=O(1)\).

\paragraph{Cross term.}
In the upper rectangle, writing \(\mathbf e_y=(0,1)\), we have
\[
 L^*b_\ell=\nu\ell^{-3/2}f'''(s)g(y)p(\tau)\,\mathbf e_y+E_\ell,\qquad
 \norm{E_\ell}_2=O(1).
\]
Indeed \(b_{\ell,2}=-\ell^{1/2}f'(s)gp\), and all other terms are at most \(O(\ell^{-1/2})\) on that strip. Replace \(J_0a\) separately on each side by its trace. The error against the displayed leading term is \(O(\ell^{1/2})\). Since the integrals of \(f'''\) on \((-1,0)\) and \((0,1)\) are \(1\) and \(-1\), the two reflected rectangles give
\begin{equation}\label{eq:div}
 \pa{L^*b_\ell,J_0a}=-2\nu\ell^{-1/2}\int_{y>0} g(y)j(y)\dd y+O(1).
\end{equation}
Both the second-harmonic jump and \(g\) reverse sign under reflection. This also follows by projecting \eqref{eq:j} for \(a\) onto \(p\) before reflection. Only the odd stream correction of harmonic two then contributes to the jump.

\paragraph{Self term.}
Only \(\partial_{xx}\psi_\ell\) has size \(\ell^{-1/2}\). Thus, piecewise,
\[
 (J_0 b_\ell)_2=\ell^{-1/2}f''(s)g(y)T(\eps U^\sharp_1p)+O(\ell^{1/2}).
\]
Indeed only \(U^\sharp_1\partial_{xx}\psi_\ell\) enters at this order. Terms with a derivative on the coefficient, a phase derivative or a mixed spatial derivative are \(O(\ell^{1/2})\) separately on each side. There is no distributional term since \(\phi_{\psi_\ell}\) is continuous. The leading coefficient has a common trace and is Lipschitz in \(x\). Freezing it costs \(O(1)\) in the pairing. The putative term of order \(\ell^{-1}\) vanishes because \(\int f'''f''=0\). The remainder contributes \(O(1)\), as do the terms containing \(L^*a\) by Cauchy--Schwarz. This proves Theorem~\ref{t:jump}, since division by \(0.997\) preserves the sign of divergence. \qed

\section{What changes under a smooth transition?}
The preceding argument uses an interior trace. It also gives two ways of testing a proposed repair.

\paragraph{Finite rank.}
Choose any \(m\) distinct heights near \(y_*\). For each height repeat the construction with that height as the centre of \(\eta\), using disjoint vertical intervals and their reflected copies. By \eqref{eq:d}, each height has \(d>0\). For sufficiently small \(\ell\), each individual pairing is negative. All mixed pairings vanish by spatial disjointness, since \(T\) acts only in time. Thus the diagonal form is negative on an \(m\)-dimensional subspace away from zero. Taking \(m>35\) gives a nonzero vector there annihilated by all 35 functionals. This conclusion involves no numerical inertia calculation. Moreover, the cell integral \(\mathcal Q^{\mathrm c}\) of \cite[Lemma 12.13]{P} stays bounded on our sequence. Its coefficients on these rectangles are bounded and it uses spatial derivatives of order at most two of the stream function at fixed temporal bandwidth. By \eqref{eq:div}, \(\mathcal Q^\sharp=\pa{L^*z,J_0z}-\norm z_+^2\) tends to minus infinity, contradicting the proposed comparison.

\paragraph{A local regularization and its limit.}
Locally replace \(h\) by its convolution in \(x\) with a smooth even probability kernel supported in \((-\delta,\delta)\). It agrees with the affine pieces outside the transition. For fixed small \(\delta>0\), on our rectangle the width is positive and all coefficients needed for one differentiation of the corrected velocity are continuous. Thus there is no cut measure or jump \eqref{eq:j2} there. This local observation gives no uniform form bound. In fact, for any \emph{fixed} test from Section~3, the new velocity coefficients converge in local \(L^1\) to the old ones by dominated convergence, since the new slopes are bounded by one. In \eqref{eq:j} move the outer derivative onto \(T L^*z\) by integration by parts. This field belongs to \(W^{1,\infty}_c\) on the rectangles since \(U\) has bounded first and second derivatives there. The pairing converges to the old pairing, since \(\phi_\psi\) also converges in local \(L^1\). Choose first one test making the pairing plus the fixed defect squares strictly negative, then let \(\delta\) decrease. Even the bound with zero on the right fails for all sufficiently small \(\delta\).

\section{Certifying the nonzero trace}
Use \(\rho=\log r\) and the upper-half-plane chart of \cite[\S10]{P},
\[
 \Theta=C\left(.98\alpha+.02\,\frac{\sinh(\gamma\alpha)}\gamma\right),
 \qquad C^{-2}=\frac{25}{121}+\frac{r^2}{4(r+100)},\quad
 \Theta(\rho,1)=\pi .
\]
On the axis \(\Theta_\alpha=C\), \(\Theta_{\alpha\alpha}=0\). The harmonic-two stream function vanishes identically along the axis. Hence its radial derivatives there vanish and the coefficient of \(p\) in \(-\Delta\Psi\) is
\[
 w_p(x_*)=-\frac{S_{\alpha\alpha}(\log x_*,0)}{x_*^2C(\log x_*)^2}.
\]
Here \(S\) is the coefficient of \(p\) in \(\Psi\). Only \code{i\_b4} and \code{c3} contribute in the list in \code{a923/env.sh} of \cite{R}. Use slot 3, counting from zero, with the real orthonormal convention in \code{a909/flow9.py}. For the clamped degree-11 angular spline, the first controls are \(0,c_1,c_2\). The first two derivative controls are \(11n c_1\) and \(11n(c_2-c_1)/2\), where \(n\) is the number of intervals. Thus the second derivative at zero is \(55n^2(c_2-3c_1)\).

For each of the two tables use these derivative controls in radial rows \(0,\ldots,11\). On the first span the de Boor update at stage \(j=1,\ldots,11\) is
\[
 v_i\gets(1-t)v_{i-1}+tv_i,\qquad
 t=\frac{\log x_*}{\log r_{i+1-j}},\qquad i=11,10,\ldots,j .
\]
The left knots are all zero. Sum the two final \(v_{11}\). The enclosed values, rounded outwards for display, are
\[
\begin{array}{c|c|c}
\text{table}&n&\text{contribution to }S_{\alpha\alpha}\\ \hline
\code{i\_b4}&52&[1.0574,1.0576]\,10^{-16}\\
\code{c3}&26&[-1.9735,-1.9733]\,10^{-14}
\end{array}
\]
For clarity, these are values of the sum's two terms before multiplying by \(-1/(x_*C)^2\). For \(u=(r-1)/(r+1)\), truncate \(2\sum_{q\ge0}u^{2q+1}/(2q+1)\) after \(N=300\) terms. The positive remainder is at most \(2u^{2N+1}/((2N+1)(1-u^2))\). Outward integer rounding on a \(10^{-70}\) grid gives \(4.06377\,10^{-15}<w_p<4.06379\,10^{-15}\). Enlarging the input log intervals for \(x_*\) and every positive radial log knot by \(10^{-15}\) on both sides still gives \(4.063\,10^{-15}<w_p<4.065\,10^{-15}\). This establishes the trace used in Section~2.

\section{One direction in the response space}
Define \(Xc=\sum_i\sqrt{\beta_i}c_i x_i\) and \(d_X(c)=\sum_i\sqrt{\beta_i}c_i d_i\) as in \cite[\S\S3--4]{P}. Let \(\beta_i^0\) denote the entries of \code{a909/beta916.npz}. Take
\[
 \beta_i=\beta_i^0/.997,\qquad
 c_i=10^{-6}n_i/\sqrt{\beta_i}\quad(0\le i<35).
\]
In file order, the signed integers \(n_i\) are
{\small
\begin{verbatim}
 -82685 -510927 1381032 56472 -141995 -1171141 410690
 626664 -386385 2139 3056 221175 -288497 153223
 17004 -160640 -27824 -9467 75114 -97693 57164
 -38492 -19757 50744 -4583 -1732 9136 15249
 -5734 -5477 1447 222 2399 -1356 -2567
\end{verbatim}
}
\noindent
The frequency columns are \code{w} summed over \code{tA,tF,tD,tE,tZ}. Only \code{tA} contributes. Exact rational sums give
\[
 .998<10^{-12}\sum_i .997\,n_i^2/\beta_i^0=|c|^2<.999,\quad
 |d_X(c)|=10^{-6}\big|\textstyle\sum_i n_i d_i\big|>6.68 .
\]
No numerical eigenvector or rounded square root is needed.

\paragraph{Restriction to a small patch.}
Use radial knots 111 through 306 of \code{tA}, and \(0\le\alpha\le10/52\). The patch lies in \(65<r<400\), well inside the end of harmonic one. Write \(P=\partial_\rho\Psi|_\alpha\), \(Q=\partial_\alpha\Psi\) for either real first-harmonic stream coefficient of \(Xc\). With \(w=\Theta_\alpha\) and \(V=\Theta_\rho\), its velocity energy per \(\dd\rho\dd\alpha\) is
\begin{equation}\label{eq:square}
 w(P-VQ/w)^2+Q^2/w\ \ge\ \frac{w}{1+V^2}P^2 ,
\end{equation}
by minimization in \(Q\). The factor \(r^{-2}\) cancels against the area element.

\section{A lower sum for the phase derivative}
The geometry in \eqref{eq:square} admits a simple bound. Since
\(\sinh\gamma/\gamma=50(\pi/C-.98)\), comparison at 5 and 12 gives \(5<\gamma<12\) throughout the patch. Put \(m=-C_\rho/C\in(0,1)\). Differentiation gives
\[
 V=m\left[-\Theta+\pi\,
 \frac{\alpha\cosh(\gamma\alpha)-\sinh(\gamma\alpha)/\gamma}
      {\cosh\gamma-\sinh\gamma/\gamma}\right].
\]
The two nonnegative quantities being subtracted are each below \(1/2\). Indeed \(\alpha<1/5\), \(\cosh(2.4)<6.1\), \(C\le2.2\), and the denominator exceeds \(.8\cosh5>56\). Thus \(w/(1+V^2)\ge .98(4/5)C\).

Let \(M_{ijh}\) be the mean of the stream coefficient in real slot \(h=1,2\) at radial knot \(\rho_i\) on angular interval \([j/52,(j+1)/52]\). Phase differentiation rotates these two orthonormal slots. Reflecting the upper half-plane, discarding other nonnegative energies and applying Cauchy--Schwarz on each rectangle gives
\begin{equation}\label{eq:lower}
 \|\dtau Xc\|_2^2\ \ge\
 2\sum_{i=111}^{305}\frac{L_i}{52(\rho_{i+1}-\rho_i)}
 \sum_{j=0}^9\sum_{h=1}^2 |M_{i+1,j,h}-M_{ijh}|^2 .
\end{equation}
For each slot the integral of \(P\) on the chart rectangle is the difference of the two means divided by 52. Its area in chart coordinates is \((\rho_{i+1}-\rho_i)/52\), giving the factor in \eqref{eq:lower}. Here \(L_i=.98(4/5)\lfloor10^6 C(\log(r_{i+1}+1))\rfloor/10^6\). Monotonicity of \(C\) justifies this downward bound. In particular the angular average is at fixed chart coordinate, exactly as required by \(P\).

\paragraph{Data convention.}
In \code{a908/xn17.py} and \code{rigc.py}, only \code{tA} contains the first temporal pair. Use slots 1 and 2 of array \code{c}, with the first and last angular controls duplicated for the even-in-\(y\) stream coefficient. The real functions are \(\sqrt2\cos\tau,\sqrt2\sin\tau\). Five additional first-harmonic spline tables enter with coefficients \(\Re\mathrm{tc}_{iq}\) and \(-\Im\mathrm{tc}_{iq}\) respectively. The other four files have zero coefficients in these five positions. The verifier checks the indices in \code{ws28.npz} and both sets of controls in \code{tails28.npz} and \code{tan28\_absorbed\_104.npz.xz}. The first two tables named here are in \code{small.tar.xz}. For each table the absolute control maximum is below 4. Thus omitting these terms in computing the means costs at most
\[
 4\cdot10^{-6}\sum_{q=0}^4\left|\sum_i n_i\,b_{iq}\right|<.019
\]
in either slot, with \(b\) the corresponding real or imaginary part. This uses nonnegative spline weights of sum one.

\paragraph{Angular integration.}
In \(u=52\alpha\) let \(t\) be the clamped uniform knots from 0 to 52, and \(N_a\) the degree-11 splines. Add one copy of each endpoint for the basis \(N^+_b\) of degree 12. The primitive is
\[
 \int_0^j N_a(u)\dd u=\frac{t_{a+12}-t_a}{12}\sum_{b>a} N^+_b(j).
\]
Indeed, differentiating the sum cancels successive interior terms and leaves \(12N_a/(t_{a+12}-t_a)\). The value at zero vanishes. Subtract adjacent primitives to obtain exact cell-average weights. At \(\rho_i\) the radial basis uses rows \(i,\ldots,i+11\), with the right-span convention.

\section{Rounding, implications and reproduction}
\paragraph{Error budget.}
The verifier takes stored real coefficients as exact binary rationals. For each radius it first divides by a power of two to put the argument in \([1,2]\), uses the log series of Section~5 with 22 terms and the same rule for \(\log 2\), then floors the lower bound to a multiple of \(10^{-15}\). The tail per series is at most \(3/3^{45}\). These knots differ from the true logarithms by less than \(10^{-13}\), the allowance also used for nearby machine log knots. All relevant computed gaps exceed .004.

Each radial interpolation fraction is a ratio of two differences with numerator between zero and denominator. Perturbing each knot by at most \(10^{-13}\) changes the ratio by at most \(4\cdot10^{-13}/.00399\). In the basis recursion each nonnegative mass splits into two, so after eleven steps the total \(\ell^1\) error is below \(2.3\cdot10^{-9}\). The mixed controls have magnitude at most 220 since the individual entries are below 22 in modulus and \(\sum|n_i|<10^7\). This gives an error below \(10^{-6}\). Flooring controls and weights on the \(10^{-12}\) grid costs less than \(10^{-7}\) more, by the same convexity and at most 21 angular and 12 radial weights. This includes flooring the mixed controls and both weighted sums.

With the table allowance of Section~7 we allow .021 at each endpoint. In \eqref{eq:lower} replace each absolute difference by its computed value minus .042, clipped below at zero. Increase each computed radial gap by \(10^{-12}\). Flooring each of the 195 resulting band bounds to thousandths gives
\[
 \|\dtau Xc\|_2^2\ \ge\ 671390509/1000>819^2,\qquad 6.68\cdot819>5470 .
\]
The retained energy also bounds \(\|(Xc)^{(1)}\|_2^2\) from below, since differentiation is isometric on this pair. This proves Theorem~\ref{t:phase}. \qed

\paragraph{Where the estimates enter.}
In \code{a908/xn17.c} the derivative Gram and its error use \(k\,\mathrm{Om}\), where \code{xn17.py} uses \(\mathrm{Om}=0.38316070181439055\). The square root in \code{xsum17.py} retains this time factor. For a common frequency, a valid bound on the physical derivative converts to a phase bound by division by its absolute frequency. The term \(4D_2 C_0^{-1/2}s^2\) in \cite[\S8]{P} requires phase units, and the bound \(\|\widetilde{Xc}\|_2\le520|c|\) used in \cite[\S9]{P} already fails on the first pair. Separately, Theorem~\ref{t:jump} shows that this multiplier does not meet hypothesis (A) of \cite[Theorem 3.1]{P}. Neither argument contradicts the existence statement of \cite[Theorem 1.1]{P} itself.

\paragraph{Verification and provenance.}
Run \code{python -I -B anc/check.py PATH} with Python 3.11+ and NumPy, where \code{PATH} is \code{prod/final\_proof} in \cite{R}. The companion reads the compressed data directly and checks their hashes. It uses no project executables. OpenAI Codex (GPT-6) and AI review agents developed and checked the arguments, wrote the verification code and drafted this note using a prior AI-assisted audit. Independent human verification is pending.

\end{document}